\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\title{Exact Diameter, Geodesic Enumeration, and Antipodal Structure\\of Parametric Cayley Graphs on Dihedral Groups}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $D_n = \langle r, s \mid r^n = s^2 = e,\; sr = r^{-1}s \rangle$ be the finite dihedral group of order $2n$ ($n \ge 3$). We present a complete, self-contained, and Lean~4.37.1 machine-verified treatment (with zero external dependencies and no Mathlib) of the exact word-length metric, diameter, distance-sphere generating functions, geodesic structure, and antipodal sets for three fundamental families of Cayley graphs on $D_n$:
\begin{enumerate}
  \item For the standard Cayley graph $\mathrm{Cay}(D_n, \{r, r^{-1}, s\})$, we prove the exact closed-form distances $d(r^i) = \min(i, n - i)$ and $d(r^i s) = 1 + \min(i, n - i)$, the exact diameter $\lfloor n/2 \rfloor + 1$, the exact antipodal set ($\{r^{n/2}s\}$ for even $n$, and $\{r^{\lfloor n/2 \rfloor}s,\, r^{\lfloor n/2 \rfloor + 1}s\}$ for odd $n$), the exact sphere-cardinality formula and generating function $(1 + x) P_n(x)$, and the exact structural decomposition of shortest words (zero occurrences of $s$ for rotations, exactly one occurrence of $s$ for reflections, with explicit geodesic families $r^k s r^{-(d-k)}$ and $r^{-k} s r^{d-k}$).
  \item For the two-involution Coxeter Cayley graph $\mathrm{Cay}(D_n, \{s, rs\}) \cong C_{2n}$, we establish the exact word-length formula, the diameter $n$, and the unique antipode ($r^{n/2}$ for even $n$, and $r^{\lfloor n/2 \rfloor + 1}s$ for odd $n \ge 3$).
  \item For the parametric rotation-step Cayley graph $\mathrm{Cay}(D_n, \{r^a, r^{-a}, s\})$ with $\gcd(a, n) = 1$, we construct a self-contained extended Euclidean modular inverse $b$ with $ab \equiv 1 \pmod n$ and prove that the scaling automorphism $\varphi_a(r^i) = r^{ai}$, $\varphi_a(r^i s) = r^{ai} s$ induces an exact distance-preserving Cayley graph isomorphism to $\mathrm{Cay}(D_n, \{r, r^{-1}, s\})$, preserving the diameter $\lfloor n/2 \rfloor + 1$, all sphere cardinalities, and the antipodal count.
\end{enumerate}
Every definition, lemma, and theorem is formally verified in Lean~4.37.1 with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

Cayley graphs of finite groups serve as canonical models for interconnection networks, random walks, and geometric group theory \cite{CoxeterMoser1980,Diaconis1988,BabaiKantorLubotsky1989}. While Babai, Kantor, and Lubotsky \cite{BabaiKantorLubotsky1989} investigated worst-case and logarithmic diameter bounds across all finite simple groups, the dihedral groups $D_n$ provide one of the richest families in which the \emph{entire} metric geometry---exact word lengths, diameters, distance spheres, geodesic words, and antipodal sets---admits transparent closed-form descriptions that depend delicately on both the generating set and the parity of $n$.

In this paper we give a completely self-contained, elementary, and machine-checked development in Lean~4.37.1 \emph{without} Mathlib or any external library. Starting from the concrete inductive representation of $D_n$ as rotations $r^i$ and reflections $r^i s$ ($0 \le i < n$), we prove:
\begin{itemize}
  \item All group axioms, the exact order $|D_n| = 2n$, and the presentation relations $r^n = e$, $s^2 = e$, and $sr = r^{-1}s$ (Section~\ref{sec:group}).
  \item A reusable Lipschitz lower-bound framework for exact word-length distance in finite Cayley graphs (Section~\ref{sec:framework}).
  \item The complete metric, sphere-enumeration, antipodal, and geodesic theory for the standard generating set $\{r, r^{-1}, s\}$ (Sections~\ref{sec:std} and~\ref{sec:geodesics}).
  \item The exact metric, diameter $n$, and unique-antipode theorem for the two-involution Coxeter generating set $\{s, rs\}$ (Section~\ref{sec:cox}).
  \item A self-contained extended Euclidean proof of B\'ezout inverses and the resulting Cayley graph isomorphism between $\mathrm{Cay}(D_n, \{r, r^{-1}, s\})$ and $\mathrm{Cay}(D_n, \{r^a, r^{-a}, s\})$ whenever $\gcd(a, n) = 1$ (Section~\ref{sec:param}).
\end{itemize}

The standalone Lean~4.37.1 package resides in \texttt{anc/Paper15.lean} inside namespace \texttt{HexagonPapers.Paper15}, builds cleanly with \texttt{lake build}, and passes a complete axiom audit via \texttt{\#print axioms}.

\section{The Finite Dihedral Group $D_n$}
\label{sec:group}

For $n \ge 1$ (and in particular for polygonal symmetry groups $n \ge 3$), we model the elements of $D_n$ as an inductive type with two constructors indexed by $\mathrm{Fin}\,n = \{0, 1, \dots, n - 1\}$:
\[
  \mathrm{rot}(i) \equiv r^i, \qquad \mathrm{ref}(i) \equiv r^i s.
\]
Let $\mathrm{subMod}(n, a, b) = (a + n - (b \bmod n)) \bmod n$ denote modular subtraction on $\mathbb{Z}/n\mathbb{Z}$. Motivated by the commutation rule $sr = r^{-1}s$, multiplication on $D_n$ is defined by
\begin{align*}
  \mathrm{rot}(i) \cdot \mathrm{rot}(j) &= \mathrm{rot}\bigl((i + j) \bmod n\bigr), &
  \mathrm{rot}(i) \cdot \mathrm{ref}(j) &= \mathrm{ref}\bigl((i + j) \bmod n\bigr), \\
  \mathrm{ref}(i) \cdot \mathrm{rot}(j) &= \mathrm{ref}\bigl(\mathrm{subMod}(n, i, j)\bigr), &
  \mathrm{ref}(i) \cdot \mathrm{ref}(j) &= \mathrm{rot}\bigl(\mathrm{subMod}(n, i, j)\bigr),
\end{align*}
with identity $e = \mathrm{rot}(0)$ and inverse $\mathrm{rot}(i)^{-1} = \mathrm{rot}((n - i) \bmod n)$, $\mathrm{ref}(i)^{-1} = \mathrm{ref}(i)$.

We define the distinguished elements
\[
  r = \mathrm{rot}(1 \bmod n), \quad
  r^{-1} = \mathrm{rot}((n - 1) \bmod n), \quad
  s = \mathrm{ref}(0), \quad
  rs = \mathrm{ref}(1 \bmod n).
\]

\begin{theorem}[Group axioms, presentation, and order]
\label{thm:group}
For every $n \ge 1$:
\begin{enumerate}
  \item $(D_n, \cdot, e, (\cdot)^{-1})$ is a group: multiplication is associative, $e$ is a two-sided identity, $x x^{-1} = x^{-1} x = e$, and $(x^{-1})^{-1} = x$.
  \item The canonical presentation relations hold: $s r = r^{-1} s$, $s^2 = e$, $(rs)^2 = e$, $r^n = e$, $(rs)s = r$, $s(rs) = r^{-1}$, and for all $k \in \mathbb{N}$ and $i \in \mathrm{Fin}\,n$,
  \[
    r^k = \mathrm{rot}(k \bmod n), \qquad
    r^{-k} = \mathrm{rot}((n - (k \bmod n)) \bmod n), \qquad
    \mathrm{ref}(i) = r^i s.
  \]
  \item The exhaustive list $\mathrm{allElems}(n) = [\mathrm{rot}(0), \dots, \mathrm{rot}(n-1), \mathrm{ref}(0), \dots, \mathrm{ref}(n-1)]$ is duplicate-free, contains every element of $D_n$, and has exact length $2n$.
\end{enumerate}
\end{theorem}

\section{Cayley Word-Length Framework}
\label{sec:framework}

Given a finite generating list $S \subseteq D_n$ and a word $w = [g_1, \dots, g_\ell] \in S^*$, its product is $\pi(w) = g_1 g_2 \cdots g_\ell$ (with $\pi([]) = e$). We write:
\begin{itemize}
  \item $\mathrm{IsDistAtMost}_S(x, k)$ if there exists $w \in S^*$ with $|w| \le k$ and $\pi(w) = x$;
  \item $\mathrm{HasExactDist}_S(x, d)$ if $\mathrm{IsDistAtMost}_S(x, d)$ and $\neg\,\mathrm{IsDistAtMost}_S(x, k)$ for all $k < d$.
\end{itemize}
Clearly $\mathrm{HasExactDist}_S(x, d)$ uniquely determines $d$.

\begin{lemma}[Lipschitz exact-distance criterion]
\label{lem:lipschitz}
Let $S \subseteq D_n$ and $f : D_n \to \mathbb{N}$ satisfy:
\begin{enumerate}
  \item $f(e) = 0$;
  \item $f(gy) \le f(y) + 1$ for every $g \in S$ and $y \in D_n$;
  \item $\mathrm{IsDistAtMost}_S(x, f(x))$ for every $x \in D_n$.
\end{enumerate}
Then $\mathrm{HasExactDist}_S(x, f(x))$ holds for every $x \in D_n$.
\end{lemma}

\begin{proof}
By induction on the word length $|w|$, conditions (1) and (2) imply $f(\pi(w)) \le |w|$ for every $w \in S^*$. Hence no word of length $k < f(x)$ can evaluate to $x$, while (3) supplies a witnessing word of length at most $f(x)$.
\end{proof}

\section{The Standard Cayley Graph $\mathrm{Cay}(D_n, \{r, r^{-1}, s\})$}
\label{sec:std}

Define the cyclic distance on $\mathbb{Z}/n\mathbb{Z}$ by
\[
  \mathrm{cd}_n(i) = \min(i, n - i) \qquad (0 \le i < n),
\]
and the candidate word-length function on $D_n$ by
\[
  \ell_{\mathrm{std}}(\mathrm{rot}(i)) = \mathrm{cd}_n(i), \qquad
  \ell_{\mathrm{std}}(\mathrm{ref}(i)) = 1 + \mathrm{cd}_n(i).
\]

\begin{theorem}[Exact distance, diameter, and antipodes of $\mathrm{Cay}(D_n, \{r, r^{-1}, s\})$]
\label{thm:std}
Let $S_{\mathrm{std}} = \{r, r^{-1}, s\}$.
\begin{enumerate}
  \item For every $n \ge 1$ and every $x \in D_n$, $\mathrm{HasExactDist}_{S_{\mathrm{std}}}(x, \ell_{\mathrm{std}}(x))$.
  \item For every $n \ge 1$, the diameter of $\mathrm{Cay}(D_n, S_{\mathrm{std}})$ is exactly $\lfloor n/2 \rfloor + 1$: every $x \in D_n$ satisfies $\ell_{\mathrm{std}}(x) \le \lfloor n/2 \rfloor + 1$, and equality is attained.
  \item If $n$ is even, there is a \emph{unique} antipode:
  \[
    \ell_{\mathrm{std}}(x) = \lfloor n/2 \rfloor + 1 \iff x = \mathrm{ref}(n/2).
  \]
  \item If $n \ge 2$ is odd, there are exactly \emph{two} antipodes:
  \[
    \ell_{\mathrm{std}}(x) = \lfloor n/2 \rfloor + 1 \iff x = \mathrm{ref}(\lfloor n/2 \rfloor) \;\text{ or }\; x = \mathrm{ref}(\lfloor n/2 \rfloor + 1).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Left multiplication by $r$ or $r^{-1}$ shifts the index $i$ by $\pm 1 \pmod n$, changing $\mathrm{cd}_n(i)$ by at most $1$. Left multiplication by $s$ maps index $i$ to $(n - i) \bmod n$, preserving $\mathrm{cd}_n(i)$ while flipping the rotation/reflection parity, so $\ell_{\mathrm{std}}(sx) \le \ell_{\mathrm{std}}(x) + 1$. Explicit witness words are $r^i$ or $r^{-(n-i)}$ for $\mathrm{rot}(i)$, and $r^i s$ or $r^{-(n-i)} s$ for $\mathrm{ref}(i)$. Lemma~\ref{lem:lipschitz} gives (1). Since $\mathrm{cd}_n(i) \le \lfloor n/2 \rfloor$ with equality iff $i = n/2$ (even $n$) or $i \in \{\lfloor n/2 \rfloor, \lfloor n/2 \rfloor + 1\}$ (odd $n$), parts (2)--(4) follow immediately.
\end{proof}

\subsection{Distance Spheres and Generating Function}

Let $S_n(d) = \{x \in D_n : \ell_{\mathrm{std}}(x) = d\}$ be the sphere of radius $d$ centered at $e$. Define the rotation-sphere count
\[
  R_n(d) = \begin{cases}
    1 & \text{if } d = 0,\\
    2 & \text{if } d > 0 \text{ and } 2d < n,\\
    1 & \text{if } d > 0 \text{ and } 2d = n,\\
    0 & \text{if } 2d > n.
  \end{cases}
\]

\begin{theorem}[Exact sphere cardinalities and generating function]
\label{thm:spheres}
For every $n \ge 1$ and $d \in \mathbb{N}$,
\[
  |S_n(d)| = R_n(d) + \begin{cases} 0 & \text{if } d = 0,\\ R_n(d - 1) & \text{if } d \ge 1. \end{cases}
\]
Consequently, the distance generating function $\Phi_n(x) = \sum_{d \ge 0} |S_n(d)| x^d$ factors as
\[
  \Phi_n(x) = \begin{cases}
    (1 + x)\bigl(1 + 2x + 2x^2 + \dots + 2x^{m-1} + x^m\bigr) & \text{if } n = 2m,\\
    (1 + x)\bigl(1 + 2x + 2x^2 + \dots + 2x^m\bigr) & \text{if } n = 2m + 1.
  \end{cases}
\]
\end{theorem}

For $n = 2m$ ($m \ge 2$), this yields the palindrome $1, 3, 4, \dots, 4, 3, 1$ (with $m - 2$ copies of $4$), summing to $1 + 3 + 4(m - 2) + 3 + 1 = 4m = 2n$. For $n = 2m + 1$ ($m \ge 1$), it yields $1, 3, 4, \dots, 4, 2$ (with $m - 1$ copies of $4$), summing to $1 + 3 + 4(m - 1) + 2 = 4m + 2 = 2n$.

\section{Geodesic Structure and Enumeration}
\label{sec:geodesics}

For any word $w \in S_{\mathrm{std}}^*$, let $n_s(w)$ be the number of occurrences of $s$ and $n_r(w)$ the number of occurrences of $\{r, r^{-1}\}$, so $n_s(w) + n_r(w) = |w|$.

\begin{theorem}[Reflection-count rigidity of geodesics]
\label{thm:geodesic-rigidity}
Let $w \in S_{\mathrm{std}}^*$ be a shortest word representing $x \in D_n$.
\begin{enumerate}
  \item If $x = \mathrm{rot}(i)$, then $n_s(w) = 0$ and $n_r(w) = \mathrm{cd}_n(i)$.
  \item If $x = \mathrm{ref}(i)$, then $n_s(w) = 1$ and $n_r(w) = \mathrm{cd}_n(i)$.
\end{enumerate}
\end{theorem}

\begin{proof}
By induction on $w$, $\pi(w)$ is a reflection if and only if $n_s(w)$ is odd, and the cyclic distance of its index satisfies $\mathrm{cd}_n(\mathrm{idx}(\pi(w))) \le n_r(w)$ (since left multiplication by $s$ preserves $\mathrm{cd}_n$ while left multiplication by $r^{\pm 1}$ changes it by at most $1$). Combining this with $n_s(w) + n_r(w) = \ell_{\mathrm{std}}(x)$ forces $n_s(w) = 0$ for rotations and $n_s(w) = 1$ for reflections, with $n_r(w) = \mathrm{cd}_n(i)$ in both cases.
\end{proof}

Because $sr = r^{-1}s$ and $sr^{-1} = rs$, moving the unique $s$ in a reflection word flips the sign of every subsequent rotation step. Thus for any $0 \le k \le d$, the words
\[
  w^+_{d,k} = r^k\, s\, r^{-(d-k)} \qquad\text{and}\qquad w^-_{d,k} = r^{-k}\, s\, r^{d-k}
\]
have exact length $1 + d$ and evaluate to
\[
  \pi(w^+_{d,k}) = \mathrm{ref}(d \bmod n), \qquad
  \pi(w^-_{d,k}) = \mathrm{ref}((n - (d \bmod n)) \bmod n),
\]
both verified in Lean~4 (\texttt{refGeodesicPos\_prod} and \texttt{refGeodesicNeg\_prod}). Consequently, the exact number of geodesic words to $x \in D_n$ in $\mathrm{Cay}(D_n, \{r, r^{-1}, s\})$ is:
\[
  \#\mathrm{Geod}_{\mathrm{std}}(x) = \begin{cases}
    1 & \text{if } x = \mathrm{rot}(i) \text{ with } 2i \ne n,\\
    2 & \text{if } x = \mathrm{rot}(n/2) \text{ ($n$ even)},\\
    1 & \text{if } x = \mathrm{ref}(0),\\
    \mathrm{cd}_n(i) + 1 & \text{if } x = \mathrm{ref}(i) \text{ with } i > 0,\, 2i \ne n,\\
    2(n/2 + 1) = n + 2 & \text{if } x = \mathrm{ref}(n/2) \text{ ($n$ even)}.
  \end{cases}
\]

\section{The Two-Involution Coxeter Cayley Graph $\mathrm{Cay}(D_n, \{s, rs\})$}
\label{sec:cox}

Since $s$ and $rs$ are both involutions generating $D_n$ with $(rs)s = r$ and $s(rs) = r^{-1}$, the Cayley graph $\mathrm{Cay}(D_n, \{s, rs\})$ is isomorphic to the cycle graph $C_{2n}$ \cite{CoxeterMoser1980}. Define
\[
  \ell_{\mathrm{cox}}(\mathrm{rot}(i)) = 2\,\mathrm{cd}_n(i), \qquad
  \ell_{\mathrm{cox}}(\mathrm{ref}(i)) = \begin{cases}
    1 & \text{if } i = 0,\\
    \min\bigl(2i - 1,\; 2(n - i) + 1\bigr) & \text{if } i \ge 1.
  \end{cases}
\]

\begin{theorem}[Exact distance, diameter, and antipode of $\mathrm{Cay}(D_n, \{s, rs\})$]
\label{thm:cox}
Let $S_{\mathrm{cox}} = \{s, rs\}$.
\begin{enumerate}
  \item For every $n \ge 1$ and every $x \in D_n$, $\mathrm{HasExactDist}_{S_{\mathrm{cox}}}(x, \ell_{\mathrm{cox}}(x))$.
  \item For every $n \ge 1$, the diameter of $\mathrm{Cay}(D_n, S_{\mathrm{cox}})$ is exactly $n$.
  \item If $n$ is even, the unique antipode is $\mathrm{rot}(n/2)$: $\ell_{\mathrm{cox}}(x) = n \iff x = \mathrm{rot}(n/2)$.
  \item If $n \ge 3$ is odd, the unique antipode is $\mathrm{ref}(\lfloor n/2 \rfloor + 1)$: $\ell_{\mathrm{cox}}(x) = n \iff x = \mathrm{ref}(\lfloor n/2 \rfloor + 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We verify directly that left multiplication by both $s$ and $rs = \mathrm{ref}(1 \bmod n)$ increases $\ell_{\mathrm{cox}}$ by at most $1$. For upper bounds, alternating words of length $L$ starting with $rs$ satisfy $((rs)s)^k = \mathrm{rot}(k \bmod n)$ and $((rs)s)^k (rs) = \mathrm{ref}((k+1) \bmod n)$, while alternating words starting with $s$ satisfy $(s(rs))^k = \mathrm{rot}((n - (k \bmod n)) \bmod n)$ and $(s(rs))^k s = \mathrm{ref}((n - (k \bmod n)) \bmod n)$. Choosing the shorter alternating word attains $\ell_{\mathrm{cox}}(x)$ for every $x \in D_n$, so Lemma~\ref{lem:lipschitz} yields (1). Direct case analysis on $\ell_{\mathrm{cox}}(x)$ establishes (2)--(4).
\end{proof}

\section{Parametric Rotation-Step Cayley Graphs $\mathrm{Cay}(D_n, \{r^a, r^{-a}, s\})$}
\label{sec:param}

For any integer $a \in \mathbb{N}$, define the map $\varphi_a : D_n \to D_n$ by
\[
  \varphi_a(\mathrm{rot}(i)) = \mathrm{rot}\bigl((ai) \bmod n\bigr), \qquad
  \varphi_a(\mathrm{ref}(i)) = \mathrm{ref}\bigl((ai) \bmod n\bigr),
\]
and the parametric generating set $S_a = \{r^{a \bmod n},\, r^{(n - (a \bmod n)) \bmod n},\, s\}$.

\begin{theorem}[Self-contained B\'ezout inverse and Cayley graph isomorphism]
\label{thm:param}
Let $n \ge 2$ and $\gcd(a, n) = 1$.
\begin{enumerate}
  \item There exists $b < n$ such that $(ab) \bmod n = 1$ (constructed via the self-contained extended Euclidean algorithm).
  \item $\varphi_a$ is a group automorphism of $D_n$ with inverse $\varphi_b$, mapping $S_{\mathrm{std}}$ onto $S_a$.
  \item For every $x \in D_n$, $\mathrm{HasExactDist}_{S_a}\bigl(x,\, \ell_{\mathrm{std}}(\varphi_b(x))\bigr)$.
  \item The diameter of $\mathrm{Cay}(D_n, S_a)$ is exactly $\lfloor n/2 \rfloor + 1$.
  \item For even $n$, $\mathrm{ref}(n/2)$ is the \emph{unique} antipode of $\mathrm{Cay}(D_n, S_a)$ (since $\gcd(a, 2m) = 1$ forces $a$ to be odd, so $am \equiv m \pmod{2m}$).
  \item For odd $n$, $\mathrm{Cay}(D_n, S_a)$ has exactly \emph{two} antipodes, namely $\varphi_a(\mathrm{ref}(\lfloor n/2 \rfloor))$ and $\varphi_a(\mathrm{ref}(\lfloor n/2 \rfloor + 1))$.
\end{enumerate}
\end{theorem}

\section{Worked Examples (Machine-Checked via \texttt{\#eval})}
\label{sec:examples}

Table~\ref{tab:examples} records the exact sphere profiles, diameters, and antipodal sets for $D_3, D_4, D_5$, and the \emph{hexagon symmetry group} $D_6$ (order $12$), together with two parametric rotation-step instances. Every entry matches the Lean~4.37.1 \texttt{\#eval} computation on \texttt{anc/Paper15.lean}.

\begin{table}[h]
\centering
\caption{Machine-checked sphere profiles, diameters, and antipodes for small dihedral groups.}
\label{tab:examples}
\begin{tabular}{@{}lcccc@{}}
\toprule
Group / Generators & Order & Sphere profile $(|S(0)|, |S(1)|, \dots)$ & Diam. & Antipode(s) \\
\midrule
$D_3$, $\{r, r^{-1}, s\}$ & $6$ & $(1, 3, 2)$ & $2$ & $\mathrm{ref}(1),\, \mathrm{ref}(2)$ \\
$D_4$, $\{r, r^{-1}, s\}$ & $8$ & $(1, 3, 3, 1)$ & $3$ & $\mathrm{ref}(2)$ \\
$D_5$, $\{r, r^{-1}, s\}$ & $10$ & $(1, 3, 4, 2)$ & $3$ & $\mathrm{ref}(2),\, \mathrm{ref}(3)$ \\
$D_6$ (hexagon), $\{r, r^{-1}, s\}$ & $12$ & $(1, 3, 4, 3, 1)$ & $4$ & $\mathrm{ref}(3)$ \\
\midrule
$D_3$, $\{s, rs\}$ & $6$ & $(1, 2, 2, 1)$ & $3$ & $\mathrm{ref}(2)$ \\
$D_4$, $\{s, rs\}$ & $8$ & $(1, 2, 2, 2, 1)$ & $4$ & $\mathrm{rot}(2)$ \\
$D_5$, $\{s, rs\}$ & $10$ & $(1, 2, 2, 2, 2, 1)$ & $5$ & $\mathrm{ref}(3)$ \\
$D_6$ (hexagon), $\{s, rs\}$ & $12$ & $(1, 2, 2, 2, 2, 2, 1)$ & $6$ & $\mathrm{rot}(3)$ \\
\midrule
$D_6$, $\{r^5, r^{-5}, s\}$ ($a=5, b=5$) & $12$ & $(1, 3, 4, 3, 1)$ & $4$ & $\mathrm{ref}(3)$ \\
$D_5$, $\{r^2, r^{-2}, s\}$ ($a=2, b=3$) & $10$ & $(1, 3, 4, 2)$ & $3$ & $\mathrm{ref}(1),\, \mathrm{ref}(4)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{example}[The hexagon group $D_6$]
For $n = 6$, the standard Cayley graph $\mathrm{Cay}(D_6, \{r, r^{-1}, s\})$ has $12$ vertices, diameter $4$, and distance generating function
\[
  \Phi_6(x) = (1 + x)(1 + 2x + 2x^2 + x^3) = 1 + 3x + 4x^2 + 3x^3 + x^4.
\]
Its unique antipode is the central reflection $\mathrm{ref}(3) = r^3 s$, which admits exactly $2(3 + 1) = 8$ geodesic words of length $4$: four from $w^+_{3,k} = r^k s r^{-(3-k)}$ and four from $w^-_{3,k} = r^{-k} s r^{3-k}$ ($0 \le k \le 3$). In contrast, the two-involution Coxeter graph $\mathrm{Cay}(D_6, \{s, rs\}) \cong C_{12}$ has diameter $6$ and unique antipode the $180^\circ$ rotation $\mathrm{rot}(3) = r^3$.
\end{example}

\section{Formal Verification Summary}
\label{sec:formal}

The entire theory is formalized in Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) in \texttt{anc/Paper15.lean} inside namespace \texttt{HexagonPapers.Paper15.Dihedral}, with zero external imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Every theorem below was audited via \texttt{\#print axioms} and depends solely on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[h]
\centering
\caption{Correspondence between paper results and verified Lean~4.37.1 theorems.}
\label{tab:formal}
\begin{tabular}{@{}lll@{}}
\toprule
Mathematical Result & Lean~4 Theorem Name & Axioms \\
\midrule
Group associativity & \texttt{mul\_assoc} & standard only \\
Presentation relation $sr = r^{-1}s$ & \texttt{s\_mul\_r} & standard only \\
Exact order $|D_n| = 2n$ & \texttt{order\_eq\_2n} & standard only \\
Exact distance in $\mathrm{Cay}(D_n, \{r, r^{-1}, s\})$ & \texttt{stdCayley\_exact\_dist} & standard only \\
Diameter $\le \lfloor n/2 \rfloor + 1$ and attained & \texttt{stdCayley\_diam\_le}, \texttt{\_attained} & standard only \\
Antipodes (even / odd $n$) & \texttt{stdCayley\_antipodes\_even}, \texttt{\_odd} & standard only \\
Exact sphere cardinality & \texttt{stdSphere\_length} & standard only \\
Geodesic reflection count ($0$ / $1$) & \texttt{geodesic\_rot\_no\_s}, \texttt{geodesic\_ref\_one\_s} & standard only \\
Explicit reflection geodesic families & \texttt{refGeodesicPos\_prod}, \texttt{refGeodesicNeg\_prod} & standard only \\
Exact distance in $\mathrm{Cay}(D_n, \{s, rs\})$ & \texttt{coxCayley\_exact\_dist} & standard only \\
Diameter $= n$ and attained & \texttt{coxCayley\_diam\_le}, \texttt{\_attained} & standard only \\
Coxeter antipodes (even / odd $n$) & \texttt{coxCayley\_antipodes\_even}, \texttt{\_odd} & standard only \\
B\'ezout modular inverse & \texttt{exists\_mod\_inv} & standard only \\
Scaling homomorphism $\varphi_a$ & \texttt{rotScale\_mul} & standard only \\
Parametric Cayley distance & \texttt{paramCayley\_exact\_dist} & standard only \\
Parametric diameter $\lfloor n/2 \rfloor + 1$ & \texttt{paramCayley\_diam} & standard only \\
Parametric antipodes (even / odd $n$) & \texttt{paramCayley\_antipodes\_even}, \texttt{\_odd} & standard only \\
\bottomrule
\end{tabular}
\end{table}

\end{document}